\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[a4paper,textwidth=152mm,hcentering,top=26mm,bottom=28mm,headsep=6mm]{geometry}
\usepackage{microtype}
\AtBeginDocument{\begingroup\footnotesize\fontencoding{OT1}\selectfont\endgroup}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A bi-Lipschitz homeomorphism between the unit ball and the unit sphere of a Hilbert space},
 pdfauthor={Samir Hamad},
 pdfsubject={The Lipschitz classification of balls, spheres and half-spaces}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}

\title[The unit ball and the unit sphere of a Hilbert space]
{A bi-Lipschitz homeomorphism between the unit ball and the
unit sphere of a Hilbert space}

\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{13 December 2026}


\begin{document}

\begin{abstract}
We propose a proof that the closed unit ball of every
infinite-dimensional Hilbert space is bi-Lipschitz homeomorphic to
its unit sphere. The homeomorphism can be chosen to preserve distances
between points of the sphere. We first construct a bi-Lipschitz
homeomorphism from $E\times[0,\infty)$ onto $E\times K$ which
fixes $E\times\{0\}$ pointwise and preserves the distance to this
subspace, where $E$ and $K$ are separable infinite-dimensional
Hilbert spaces. We also obtain
a uniform homeomorphism between the unit ball and the unit sphere
of every Banach space containing a complemented copy of $\ell_p$,
$1\le p<\infty$.
\end{abstract}
\maketitle

\section{Introduction}

We denote the closed unit ball and the unit sphere of a Banach
space $X$ by $B_X$ and $S_X$, respectively. Benyamini and Sternfeld
\cite{bs} proved that $S_X$ is a Lipschitz retract of $B_X$ whenever
$X$ is infinite-dimensional. One may ask whether there is a Lipschitz
bijection of $B_X$ onto $S_X$ with Lipschitz inverse. The same
question can be asked for uniformly continuous maps in both
directions. See \cite[Problem~2.2]{ben}.

As observed in \cite{ben}, the first question has a negative answer
for the space of Gowers and Maurey \cite{gm}. Indeed, this space is
separable and reflexive and is not isomorphic to any of its proper
subspaces. By \cite[Theorem~2.7]{ben}, a bi-Lipschitz embedding
$g$ of its ball into its sphere would be G\^ateaux differentiable
at some interior point $a$. The derivative would be bounded below.
If $x^*$ is a norming functional for $g(a)$, then $x^*g$ attains
its maximum at $a$. Hence the range of the derivative would be
contained in $\ker x^*$.

We consider the first question for Hilbert spaces.

\begin{theorem}\label{thm:main}
Let $H$ be an infinite-dimensional real or complex Hilbert space.
There is a bi-Lipschitz homeomorphism $f:B_H\to S_H$ such that
\[
             \|f(x)-f(y)\|=\|x-y\|\qquad(x,y\in S_H).
\]
\end{theorem}

Ives \cite[Theorem~2.2]{ives} showed that, for a separable
infinite-dimensional Hilbert space $H$, the spaces $B_H$ and
$S_H$ are bi-Lipschitz homeomorphic if and only if $H$ is
bi-Lipschitz homeomorphic to a closed half-space in $H$.
We use his inversion argument. The additional
assertion concerning the restriction of $f$ to $S_H$ comes from
the first equality in the following theorem. We equip products
of Hilbert spaces with the Hilbert space norm.

\begin{theorem}\label{thm:half}
Let $E$ and $K$ be separable infinite-dimensional real Hilbert
spaces. There is a bi-Lipschitz homeomorphism
\[
                F:E\times[0,\infty)\longrightarrow E\times K
\]
such that $F(x,0)=(x,0)$ and, writing $F(x,r)=(y,z)$, we have
$\|z\|=r$.
\end{theorem}

In particular, for each $r>0$ the map $F$ takes $E\times\{r\}$
onto $E\times rS_K$. To explain the construction, suppose for the
moment that $E=\ell_2(\Z,A)$ for a Hilbert space $A$. We will find
a Lipschitz map $V$ from $A$ into the orthogonal group of $K$ and,
for each $b\in S_K$, a bi-Lipschitz homeomorphism $T_b$ of $A$
onto itself such that
\[
                 V(T_ba)b=V(a)e\qquad(a\in A)
\]
for a fixed $e\in S_K$. Thus from $c=T_ba$ and $d=V(a)e$ we
recover first $b=V(c)^*d$ and then $a=T_b^{-1}c$. On the other
hand, we can determine $d$ before choosing $b$.

We apply this observation to successive coordinates of $x$ at
scales $2^{-n}$. The direction $d$ obtained at the $n$-th
coordinate serves as $b$ at the $(n-1)$-st coordinate. At scales
smaller than $r/2$ we can determine all the directions at once.
At scales larger than $r$ the coordinates of $x$ remain unchanged.
For the inverse we start with the direction $z/\|z\|$ and use
successive adjoints. As these are isometries, each error enters
the estimate for the direction with coefficient one.

We work over the reals in the proof, passing to the underlying
real space when necessary. The letter $C$ denotes a positive
constant which may change from one occurrence to the next.

\section{Paths of orthogonal operators}

Let $\mathfrak g$ be the real Hilbert space of skew-adjoint
Hilbert--Schmidt operators on $K$ and put
\[
                     A=L^2([0,1],\mathfrak g).
\]
We write $\|\cdot\|_{\HS}$ and $\|\cdot\|_{\op}$ for the
Hilbert--Schmidt norm and the operator norm, respectively.
For $a\in A$ let $U_a$ be the solution of
\begin{equation}\label{eq:ode}
        U_a'(t)=a(t)U_a(t),\qquad U_a(0)=I,
\end{equation}
and put $V(a)=U_a(1)$. The products of operator-valued functions
below are taken pointwise.

\begin{lemma}\label{lem:paths}
For every $a\in A$ the solution of \eqref{eq:ode} is unique,
absolutely continuous in the operator norm and orthogonal at every
$t\in[0,1]$. Moreover, for $a,c\in A$,
\begin{equation}\label{eq:lip}
       \sup_{0\le t\le1}\|U_a(t)-U_c(t)\|_{\op}\le\|a-c\|_A .
\end{equation}
\end{lemma}

\begin{proof}
Since $\int_0^1\|a(t)\|_{\op}\,dt\le\|a\|_A$, the successive
terms obtained by iterating the integral equation
\[
              U(t)=I+\int_0^t a(s)U(s)\,ds
\]
are bounded in operator norm by $\|a\|_A^j/j!$, $j\ge0$.
This gives existence and uniqueness. Differentiating $U_a^*U_a$
gives $U_a^*U_a=I$. Also $U_aU_a^*$ and the constant function $I$
both solve $Z'=aZ-Za$ with $Z(0)=I$. Uniqueness for this equation
gives $U_aU_a^*=I$. Finally,
\[
            (U_a^*U_c)'=U_a^*(c-a)U_c
\]
almost everywhere. Integrating and using orthogonality gives
\[
 \|U_a(t)-U_c(t)\|_{\op}
 =\|I-U_a(t)^*U_c(t)\|_{\op}
 \le\int_0^t\|a(s)-c(s)\|_{\op}\,ds\le\|a-c\|_A .
 \qedhere
\]
\end{proof}

We next choose paths taking each $b\in S_K$ to the same point.
We need the coefficients in \eqref{eq:ode} to depend
Lipschitz continuously on $b$.

\begin{lemma}\label{lem:section}
There exist $e\in S_K$ and a bounded Lipschitz map $b\mapsto p_b$
from $S_K$ into $A$ such that $V(p_b)b=e$ for every $b\in S_K$.
\end{lemma}

\begin{proof}
Let $R:B_K\to S_K$ be a Lipschitz retraction as in \cite{bs}
and put $e=R(0)$. Choose an integer $m>4\operatorname{Lip}(R)$.
For $b\in S_K$ let $w_b$ be affine on each interval
$[(j-1)/m,j/m]$, $1\le j\le m$, with
\[
             w_b(j/m)=R((1-j/m)b)\qquad(0\le j\le m).
\]
Consecutive values are at distance at most $1/4$. Thus
$3/4\le\|w_b(t)\|\le1$ for every $t$. Both $w_b$ and $w_b'$ are
bounded and Lipschitz in $b$ as elements of $L^\infty([0,1],K)$.
Indeed, for the derivatives the Lipschitz constant is at most
$2m\operatorname{Lip}(R)$.

Writing $(u\otimes v)x=\langle x,v\rangle u$, put
\[
             p_b=\frac{w_b'\otimes w_b-w_b\otimes w_b'}
                           {\|w_b\|^2}.
\]
This operator is skew-adjoint almost everywhere. Since
$\|u\otimes v\|_{\HS}=\|u\|\|v\|$, the preceding estimates give
the required bounds in $A$. Direct differentiation shows that
\[
       \left(\frac{w_b}{\|w_b\|}\right)'
              =p_b\,\frac{w_b}{\|w_b\|}\quad\text{a.e.}
\]
As $w_b(0)=b$, uniqueness gives $U_{p_b}(t)b=w_b(t)/\|w_b(t)\|$.
At $t=1$ the right hand side is $e$.
\end{proof}

\begin{proposition}\label{prop:change}
For $0\le s\le1$ and $b\in S_K$ there are bijections
$T_{s,b}:A\to A$ such that
\begin{equation}\label{eq:endpoints}
         T_{0,b}=\Id_A,\qquad V(T_{1,b}a)b=V(a)e .
\end{equation}
For either choice $D_{s,b}=T_{s,b}-\Id_A$ or
$D_{s,b}=T_{s,b}^{-1}-\Id_A$ we have
\begin{equation}\label{eq:displacement}
 \begin{split}
 \|D_{s,b}(a)\|_A&\le C,\\
 \|D_{s,b}(a)-D_{t,d}(c)\|_A
     &\le C\big(\|a-c\|_A+|s-t|+\|b-d\|\big)
 \end{split}
\end{equation}
for all $a,c\in A$, $s,t\in[0,1]$ and $b,d\in S_K$.
\end{proposition}

\begin{proof}
For $p\in A$ put
\[
          L_p(a)=a+U_a p U_a^*,\qquad \bar p=-U_p^*pU_p .
\]
Orthogonal conjugation preserves $\mathfrak g$ and its norm.
By the product rule,
\[
      (U_aU_p)'=aU_aU_p+U_a pU_p=L_p(a)U_aU_p.
\]
It follows that $U_{L_p(a)}=U_aU_p$. Also $U_{\bar p}=U_p^*$.
The assignment $a\mapsto U_a$ is injective since $a=U_a'U_a^*$
almost everywhere. Consequently $L_p^{-1}=L_{\bar p}$.

For $a,c,p,q\in A$ we have $\|L_p(a)-a\|_A=\|p\|_A$ and
\begin{equation}\label{eq:conjugation}
 \|U_a p U_a^*-U_c q U_c^*\|_A
       \le \|p-q\|_A+2\|q\|_A\|a-c\|_A .
\end{equation}
Indeed, change $p$ to $q$ first and then change the two orthogonal
factors one at a time, using \eqref{eq:lip} and the ideal property of
the Hilbert--Schmidt norm. The same estimate with $U_a$ and $U_c$
replaced by their adjoints shows that $p\mapsto\bar p$ is Lipschitz
on every bounded subset of $A$.

Take $T_{s,b}=L_{s p_b}$ with $p_b$ as in Lemma~\ref{lem:section}.
Then $V(T_{s,b}a)=V(a)V(s p_b)$, which proves
\eqref{eq:endpoints}. Both $(s,b)\mapsto s p_b$ and
$(s,b)\mapsto\overline{s p_b}$ are bounded Lipschitz maps.
Applying \eqref{eq:conjugation} to each of them gives
\eqref{eq:displacement}.
\end{proof}

\section{The closed half-space}

We may take $E=\ell_2(\Z,A)$, since $A$ is a separable
infinite-dimensional real Hilbert space. For $n\in\Z$ put
\[
 \lambda_n=2^{-n},\qquad
 s_n(r)=\max\{0,\min\{1,r/\lambda_n-1\}\}\qquad(r\ge0).
\]
For $r>0$ choose $k\in\Z$ such that
$\lambda_k\le r\le2\lambda_k$. Then $s_n(r)=0$ for $n<k$
and $s_n(r)=1$ for $n>k$. We usually write $s_n=s_n(r)$.

For $x=(x_n)_{n\in\Z}\in E$ we seek $y\in E$ and $b_n\in S_K$
satisfying
\begin{equation}\label{eq:rec}
    y_n=\lambda_n T_{s_n,b_n}(x_n/\lambda_n),\qquad
    b_{n-1}=V(y_n/\lambda_n)b_n \qquad(n\in\Z).
\end{equation}
When $s_n=1$, the second equality reduces to
$b_{n-1}=V(x_n/\lambda_n)e$ by \eqref{eq:endpoints}. When $s_n=0$,
the first equality simply reads $y_n=x_n$.

\begin{lemma}\label{lem:bij}
For every $x\in E$ and $r>0$ the equations \eqref{eq:rec} have a
unique solution. The limit $u=\lim_{n\to-\infty}b_n$ exists and
the map
\[
         F(x,r)=(y,ru)\quad(r>0),\qquad F(x,0)=(x,0)
\]
is a bijection of $E\times[0,\infty)$ onto $E\times K$. Moreover,
\begin{equation}\label{eq:close}
                         \|y-x\|_E\le Cr .
\end{equation}
\end{lemma}

\begin{proof}
The equations determine
\begin{equation}\label{eq:right}
           b_n=V(x_{n+1}/\lambda_{n+1})e\qquad(n\ge k).
\end{equation}
This gives $y_n$ for $n\ge k$ and $b_{k-1}$. For $n<k$ we have
$y_n=x_n$, and the second equation in \eqref{eq:rec} determines
the remaining $b_n$ successively. These choices satisfy both
equations and are forced by them, also when there are two possible
choices of $k$. By \eqref{eq:displacement},
\[
 \|y-x\|_E\le C\left(\sum_{n\ge k}\lambda_n^2\right)^{1/2}
            =\frac{2C}{\sqrt3}\lambda_k\le\frac{2C}{\sqrt3}r .
\]
In particular $y\in E$.

For $w\in E$ and $n\in\Z$ we have, by \eqref{eq:lip} and
$V(0)=I$,
\begin{equation}\label{eq:series}
 \sum_{j\le n}\|V(w_j/\lambda_j)-I\|_{\op}
 \le\sum_{j\le n}\frac{\|w_j\|_A}{\lambda_j}
 \le\frac{2}{\sqrt3\,\lambda_n}\|w\|_E .
\end{equation}
Hence $\sum_{j\le k}\|b_{j-1}-b_j\|<\infty$ and $u$ exists in $S_K$.

Conversely, let $y\in E$, $r>0$ and $u\in S_K$ be given.
Put $D_j=V(y_j/\lambda_j)^*$ and define
\begin{equation}\label{eq:inverse}
 b_n=\lim_{l\to-\infty} D_nD_{n-1}\cdots D_l u,\qquad
 x_n=\lambda_n T_{s_n,b_n}^{-1}(y_n/\lambda_n).
\end{equation}
For $l'<l\le n$ the difference of the two products starting at
$l'$ and $l$ has operator norm at most
$\sum_{j=l'}^{l-1}\|D_j-I\|_{\op}$. Thus the limit exists by
\eqref{eq:series}, and
$\|b_n-u\|\le\sum_{j\le n}\|D_j-I\|_{\op}\to0$ as $n\to-\infty$.
This is the only sequence with this limit satisfying
$b_n=D_n b_{n-1}$, since the distance between two such sequences
is constant in $n$. Applying \eqref{eq:displacement} to the
inverse maps gives \eqref{eq:close} and $x\in E$. Now
\eqref{eq:rec} holds, so that \eqref{eq:inverse} gives precisely
the inverse of $F$ for $r>0$. The case $r=0$ follows from the
definition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:half}]
We first fix $r>0$ and write $F(x,r)=(y,ru)$,
$F(x',r)=(y',ru')$. We use primes also for the second sequence of
directions in \eqref{eq:rec}. By \eqref{eq:lip} and \eqref{eq:right},
\[
       \lambda_n\|b_n-b_n'\|\le2\|x_{n+1}-x_{n+1}'\|_A
                       \qquad(n\ge k).
\]
Together with \eqref{eq:displacement} this gives
\[
 \|y_n-y_n'\|_A\le C\big(\|x_n-x_n'\|_A+
                          \|x_{n+1}-x_{n+1}'\|_A\big)
                       \qquad(n\ge k).
\]
For $n<k$ we have $y_n-y_n'=x_n-x_n'$. Hence
$\|y-y'\|_E\le C\|x-x'\|_E$. Applying the second equality in
\eqref{eq:rec} successively and using \eqref{eq:lip}, we get
\[
 \|u-u'\|\le\|b_k-b_k'\|+
           \sum_{j\le k}\frac{\|y_j-y_j'\|_A}{\lambda_j}.
\]
It follows from \eqref{eq:series} and $r\le2\lambda_k$ that
\begin{equation}\label{eq:fixforward}
          \|y-y'\|_E+r\|u-u'\|\le C\|x-x'\|_E .
\end{equation}

For the reverse inequality we use \eqref{eq:inverse}. Comparing one
orthogonal factor at a time gives
\begin{equation}\label{eq:conv}
 \lambda_n\|b_n-b_n'\|
 \le\lambda_n\|u-u'\|+\sum_{j\le n}2^{j-n}\|y_j-y_j'\|_A .
\end{equation}
The $\ell_2$-norm of the last sum, as a sequence in $n$, is at
most $2\|y-y'\|_E$. Indeed, it is the sum of translates of
$(\|y_j-y_j'\|_A)_{j\in\Z}$ multiplied by $2^{-l}$, $l\ge0$.
We need the first term of \eqref{eq:conv} only for $n\ge k$.
Consequently
\[
 \left(\sum_{n\ge k}\lambda_n^2\|b_n-b_n'\|^2\right)^{1/2}
 \le \frac{2}{\sqrt3}r\|u-u'\|+2\|y-y'\|_E .
\]
Using \eqref{eq:displacement} for the inverse in \eqref{eq:inverse}
and recalling that $x_n=y_n$ for $n<k$, we obtain
\begin{equation}\label{eq:fixinverse}
           \|x-x'\|_E\le C\big(\|y-y'\|_E+r\|u-u'\|\big).
\end{equation}

We now let $r$ vary in $[\lambda_k,2\lambda_k]$. Only $s_k$
varies on this interval. If we keep $x$ fixed, then $b_n$ is
independent of $r$ for all $n\ge k$ by \eqref{eq:right}. Thus only
$y_k$ can change. For two radii $r,r'$ in the interval, writing
$F(x,r)=(y,ru)$ and $F(x,r')=(y',r'u')$, we get
\[
 \|y_k-y_k'\|_A\le C\lambda_k|s_k(r)-s_k(r')|=C|r-r'|.
\]
For $n<k$ the same orthogonal operators occur in the two
recursions. Hence
\[
 \|u-u'\|=\|b_{k-1}-b_{k-1}'\|
         \le\frac{\|y_k-y_k'\|_A}{\lambda_k}.
\]
Since $r\le2\lambda_k$, this proves
$\|F(x,r)-F(x,r')\|\le C|r-r'|$.

For the inverse, keep $y$ and $u$ fixed. All the $b_n$ in
\eqref{eq:inverse} are independent of $r$. Only $x_k$ can change,
so \eqref{eq:displacement} gives
\[
             \|F^{-1}(y,ru)-F^{-1}(y,r'u)\|\le C|r-r'|.
\]
The two estimates are independent of $k$. Subdividing at dyadic
points proves them for any two positive radii, and
\eqref{eq:close} gives the estimates at zero.

Combining the first estimate with \eqref{eq:fixforward} proves
that $F$ is Lipschitz. For the inverse, apply \eqref{eq:fixinverse}
at the smaller radius and then vary the radius. The result follows
from
\[
 |r-r'|\le\|ru-r'u'\|,\qquad
 \min\{r,r'\}\|u-u'\|\le 2\|ru-r'u'\| .
 \qedhere
\]
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}

Fix $v\in S_H$ and put $Y=v^\perp$ in the underlying real Hilbert
space. We first obtain a bi-Lipschitz homeomorphism
\[
             \Phi:Y\times[0,\infty)\longrightarrow Y
\]
such that $\Phi(y,0)=Ly$ for a linear isometric embedding $L:Y\to Y$.
Indeed, write $Y=Z\oplus_2 E$, where $E$ is separable and
infinite-dimensional. Choose a separable infinite-dimensional
real Hilbert space $K$ and a surjective linear isometry
$W:E\oplus_2 K\to E$. With $F$ as in Theorem~\ref{thm:half}, put
\[
       \Phi((z,x),r)=(z,WF(x,r)),\qquad L(z,x)=(z,W(x,0)).
\]
This also takes care of the nonseparable case.

Following Ives \cite{ives}, let
\[
 M=\{tv+y:t\ge1,\ y\in Y\},\qquad N=v+Y,\qquad
 Jx=\frac{x}{\|x\|^2}\quad(x\ne0).
\]
The map $g:M\to N$ given by
\[
                  g((1+r)v+y)=v+\Phi(y,r)
\]
is bi-Lipschitz and onto. We have $g(v)=v$ and
$\|g(x)\|^2=1+\|g(x)-v\|^2$. Since $\|x\|\ge1$ on $M$, it follows
by applying the Lipschitz estimates for $g$ and $g^{-1}$ at $v$ that
\[
                 C^{-1}\|x\|\le\|g(x)\|\le C\|x\|\quad(x\in M).
\]
Put $B=(v+B_H)/2$ and $S=(v+S_H)/2$. The identities
\[
 \left\|Jx-\frac v2\right\|^2-\frac14
     =\frac{1-\langle x,v\rangle}{\|x\|^2},\qquad
 \|Jx-Jy\|=\frac{\|x-y\|}{\|x\|\|y\|}
\]
show that $J$ takes $M$ onto $B\setminus\{0\}$ and $N$ onto
$S\setminus\{0\}$. For distinct $x,y\in M$ we have
\[
 \frac{\|Jg(x)-Jg(y)\|}{\|Jx-Jy\|}
 =\frac{\|g(x)-g(y)\|}{\|x-y\|}
     \frac{\|x\|\|y\|}{\|g(x)\|\|g(y)\|}.
\]
The right hand side is bounded above and bounded away from zero.
As $\|Jg(x)\|/\|Jx\|=\|x\|/\|g(x)\|$, the map $h=JgJ$ extends
by $h(0)=0$ to a bi-Lipschitz homeomorphism from $B$ onto $S$.

To check the assertion about the sphere, extend $L$ to a linear
isometric embedding $\widetilde L:H\to H$ by $\widetilde L v=v$.
On $N$ we have $g=\widetilde L$. Since $\widetilde L$ commutes
with $J$, we get $h|_S=\widetilde L|_S$. Thus the map
\[
                   f(x)=2h\left(\frac{v+x}{2}\right)-v
\]
is a bi-Lipschitz homeomorphism of $B_H$ onto $S_H$ and satisfies
$f(x)=\widetilde Lx$ for every $x\in S_H$.\qed

\begin{remark}
The restriction of $f$ to $S_H$ maps $S_H$ onto the unit sphere
of a subspace of infinite codimension in $H$. Indeed, the
orthogonal complement of $W(E\times\{0\})$ in $E$ is
$W(\{0\}\times K)$. This leaves precisely the complement of
$S_{\widetilde L(H)}$ in $S_H$ for the image of the open ball.
\end{remark}

\section{Some consequences for Banach spaces}

We now turn to the question of uniform homeomorphisms. Recall
that a uniform homeomorphism is a bijection which is uniformly
continuous in both directions. If $h:S_X\to S_Y$ is a uniform
homeomorphism, then so is its radial extension
$\widehat h:B_X\to B_Y$ given by
\[
      \widehat h(x)=\|x\|h(x/\|x\|)\quad(x\ne0),\qquad
      \widehat h(0)=0 .
\]
See \cite[Proposition~2.9]{os}. The corresponding assertion for
bi-Lipschitz maps follows from
\begin{equation}\label{eq:radial}
     t\norm{\frac{x}{t}-\frac{x'}{t'}}
        \le\|x-x'\|+t'-t\qquad
        (0<t\le t',\ \|x'\|\le t').
\end{equation}
In particular, $h^{-1}f\widehat h:B_X\to S_X$ is a uniform
homeomorphism whenever $f:B_Y\to S_Y$ is one, and similarly
for bi-Lipschitz homeomorphisms. We may therefore replace a norm
by any equivalent norm, since the radial map between the two
spheres is bi-Lipschitz.

\begin{proposition}\label{prop:sum}
Let $Y$ be a complemented subspace of a Banach space $X$. If
$B_Y$ and $S_Y$ are uniformly homeomorphic, then so are $B_X$ and
$S_X$. The same holds for bi-Lipschitz homeomorphisms.
\end{proposition}

\begin{proof}
Write $X=Z\oplus_1 Y$ after an equivalent renorming. Let
$f:B_Y\to S_Y$ be a uniform homeomorphism. For $(z,y)\in B_X$
put $t=1-\|z\|$ and define
\[
        G(z,y)=
        \begin{cases}
           (z,t f(y/t)),&t>0,\\
           (z,0),&t=0.
        \end{cases}
\]
Then $G$ takes $B_X$ onto $S_X$ and the same formula with $f^{-1}$
gives its inverse. For two points with $0<t\le t'$, the distance
between the second components of their images is at most
\[
          t\|f(y/t)-f(y'/t')\|+t'-t .
\]
Here $t'-t\le\|z-z'\|$. For small $t$ the first summand is at
most $2t$, and for $t$ bounded away from zero we use
\eqref{eq:radial} and the uniform continuity of $f$. When $f$ is
Lipschitz, \eqref{eq:radial} gives a Lipschitz estimate directly.
The case $t=0$ is immediate. The same argument applies to $G^{-1}$.
\end{proof}

\begin{corollary}\label{cor:consequences}
Let $X$ be a Banach space.
\begin{enumerate}
\item If $X$ contains a complemented copy of $\ell_2$, then
$B_X$ and $S_X$ are bi-Lipschitz homeomorphic.
\item If $X$ contains a complemented subspace isomorphic to a
separable infinite-dimensional Banach lattice of finite cotype,
then $B_X$ and $S_X$ are uniformly homeomorphic. In particular,
this holds if $X$ contains a complemented copy of $\ell_p$ for
some $1\le p<\infty$.
\end{enumerate}
\end{corollary}

\begin{proof}
The first assertion follows from Theorem~\ref{thm:main} and
Proposition~\ref{prop:sum}. For the second assertion, the unit
sphere of such a lattice is uniformly homeomorphic to $S_{\ell_1}$
by Chaatit \cite[Corollary~2.11]{ch}. For spaces with an
unconditional basis this is the theorem of Odell and Schlumprecht
\cite[Theorem~2.1]{os}. The Mazur map
\[
   (x_j)_j\longmapsto
     \big(\operatorname{sgn}(x_j)|x_j|^{p/2}\big)_j
\]
takes $S_{\ell_p}$ uniformly homeomorphically onto $S_{\ell_2}$,
where $\operatorname{sgn}(z)=z/|z|$ for $z\ne0$ and
$\operatorname{sgn}(0)=0$. Taking $p=1$ and using the radial
extension proves the assertion for the lattice. Now apply
Proposition~\ref{prop:sum}.
\end{proof}

For the uniform assertion one can sometimes dispense with the
projection onto $Y$.

\begin{proposition}\label{prop:quotient}
Let $Y$ be a closed subspace of a Banach space $X$ and
$Q:X\to X/Y$ the quotient map. Assume that there is a uniformly
continuous map $\sigma:B_{X/Y}\to X$ with $Q\sigma(w)=w$ for
all $w\in B_{X/Y}$. If the unit ball and the unit sphere of
either $Y$ or $X/Y$ are uniformly homeomorphic, then so are
$B_X$ and $S_X$.
\end{proposition}

\begin{proof}
Subdividing the segments $[0,w]$ into a fixed number of equal
parts shows that $\sigma$ is bounded. Put $\tau(0)=0$ and
$\tau(w)=\|w\|\sigma(w/\|w\|)$ for $w\ne0$. Then $\tau$ is
uniformly continuous on bounded sets by \eqref{eq:radial}.
The maps
\[
   x\longmapsto(x-\tau(Qx),Qx),\qquad (y,w)\longmapsto y+\tau(w)
\]
are mutually inverse positively homogeneous bijections between
$X$ and $Y\oplus_1(X/Y)$. Both are bounded and uniformly
continuous on bounded sets. By homogeneity, boundedness of each
map on its unit sphere gives a positive lower bound for the norm
of the other map on its unit sphere. Normalizing the images of
unit vectors therefore gives mutually inverse uniform
homeomorphisms of the spheres. The result follows from
Proposition~\ref{prop:sum} and the radial extension.
\end{proof}

\begin{remark}
When $X$ is uniformly convex one may take for $\sigma(w)$ the
representative of smallest norm. It exists by reflexivity and is
unique by strict convexity. To see the uniform continuity, take
$w_n,w_n'\in B_{X/Y}$ with $\|w_n-w_n'\|\to0$ and choose
$d_n\to0$ with $Qd_n=w_n-w_n'$. Put $x_n=\sigma(w_n)$ and
$x_n'=\sigma(w_n')+d_n$. Both belong to the same coset, so
\[
 \|w_n\|\le\left\|\frac{x_n+x_n'}{2}\right\|
 \le\max\{\|x_n\|,\|x_n'\|\}\le\|w_n\|+2\|d_n\| .
\]
If $\|x_n-x_n'\|$ stays bounded away from zero along a subsequence,
so does the maximum of the two norms. Dividing by this maximum
contradicts uniform convexity.
\end{remark}

We finish with a uniform version of the half-space reduction.
Here the distinction between a Banach space and one of its
hyperplanes is relevant.

\begin{proposition}\label{prop:reduction}
Let $Y$ be a closed real hyperplane in a Banach space $X$.
The following assertions are equivalent.
\begin{enumerate}
\item $B_X$ and $S_X$ are uniformly homeomorphic.
\item There is a bijection of $Y\times[0,\infty)$ onto $Y$ such
that both the map and its inverse are uniformly continuous on
every bounded subset of their respective domains.
\end{enumerate}
\end{proposition}

\begin{proof}
We may assume that $X=\R\oplus_2 Y$. Put $v=(1,0)$,
$M=[1,\infty)\times Y$, $N=\{1\}\times Y$,
$B=(v+B_X)/2$ and $S=(v+S_X)/2$. As before, let
$Jx=x/\|x\|^2$ for $x\ne0$. For $x=(t,y)\ne0$ we have
\[
           \|Jx-v/2\|^2-\tfrac14=(1-t)/\|x\|^2 .
\]
Thus $J$ interchanges $M$ and $B\setminus\{0\}$, and $N$ and
$S\setminus\{0\}$. It is Lipschitz on each annulus
$\{x:a\le\|x\|\le b\}$ with $0<a<b<\infty$.

Suppose (1) holds. We may choose a uniform homeomorphism
$h:B\to S$ with $h(0)=0$. Indeed, given any two points of $S_X$,
choose an invertible linear map on their span taking one point
to the other and extend it by the identity on a closed complement.
Normalizing its values on $S_X$ gives a bi-Lipschitz homeomorphism
of $S_X$ taking the first point to the second. Translating and
rescaling gives the same assertion for $S$. Since $h^{-1}$ is
uniformly continuous at zero, $h$ takes sets bounded away from
zero to sets bounded away from zero. The same holds for $h^{-1}$.
It follows that $JhJ:M\to N$ and its inverse are uniformly
continuous on bounded sets.

Conversely, let $g:M\to N$ be a bijection as in (2), after
identifying the two pairs of spaces by isometries. Both $g$ and
$g^{-1}$ take bounded sets to bounded sets. Indeed, intersect
the domain with a ball about $v$ and subdivide the segments
from $v$ into sufficiently short intervals. Consequently
$\|g(x)\|\to\infty$ uniformly as $\|x\|\to\infty$, and likewise
for $g^{-1}$. Thus $JgJ$ extends continuously at zero by the
value zero, as does its inverse. On the complement of any
neighbourhood of zero in $B$ the extension is uniformly continuous
by the annulus estimate. This gives uniform continuity on $B$,
since two sufficiently close points either both lie near zero or
both lie outside a smaller neighbourhood of zero. The same
argument applies to the inverse on $S$.
\end{proof}

These arguments leave the uniform question in
\cite[Problem~2.2]{ben} undecided for general Banach spaces.
For instance, by a result of Baudier, Lancien and
Schlumprecht \cite[Corollary~B]{bls}, even $B_{\ell_2}$ does not
embed uniformly into Tsirelson's original space $T^*$. Hence
by radial extension no infinite-dimensional subspace of $T^*$
has its unit sphere uniformly homeomorphic to $S_{\ell_2}$.

\section*{Acknowledgments}

The original draft was generated exclusively by ChatGPT, referred
to by the author as GPT-Astra 6.3, in response to a request to
solve the uniform part of Problem~2.2 of \cite{ben}.
The manuscript has so far undergone almost no human revision, and
the arguments have not been subjected to systematic independent
verification.

\end{document}